\documentclass{amsart}
\usepackage[margin=1in]{geometry}
\usepackage{cmap}
\IfFileExists{lmodern.sty}{\usepackage[T1]{fontenc}\usepackage{lmodern}}{}
\usepackage{amsmath,amssymb,amsthm,booktabs,verbatim,xcolor,enumitem}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\title[Reciprocal Mersenne subsums II]{On the Rationality of Reciprocal Mersenne Subsums II:\\ Reset Chains and Certificates through Order 16,384}
\author{C.\,M. Hong}
\address{Orchestration AI, Inc.}
\date{19 December 2026 \quad Version 1\quad DOI \href{https://doi.org/10.5281/zenodo.25426138}{10.5281/zenodo.25426138}}

\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black,hypertexnames=false]{hyperref}
\hypersetup{pdftitle={On the Rationality of Reciprocal Mersenne Subsums II: Reset Chains and Certificates through Order 16,384},pdfauthor={C. M. Hong}}

\begin{document}

\begin{abstract}
For each integer $2\le r\le16\,384$ we give a computer-assisted proof that
$1/2$ has a unique infinite Boolean representation using the weights
$\sum_{j=1}^r2^{-jn}$. The first paper in this series certified orders
through $30$. Here a single chain of reset positions works for all
$16\,383$ orders. At each reset, the prefix determines the next block of digits. We check the first $185\,640$
positions separately for each order, verify $2\,288$ common reset
boundaries, and continue the chain indefinitely by a sieve. The method
also allows the order to vary with the exponent after the initial
prefix. For the original weights $1/(2^n-1)$ we certify a forced prefix
through depth $2^{31}+64$. Whether it extends indefinitely remains open.
\end{abstract}
\maketitle

\section{Introduction}
Erd\H{o}s Problem~257 \cite{EP257,Erdos88} asks whether
$\sum_{n\in A}(2^n-1)^{-1}$ is irrational for every infinite set
$A$ of positive integers. We consider the target $1/2$. Any representation
of this target would have infinite support, since a finite sum has odd
reduced denominator. Truncating each geometric series gives the weights
\[
 w_n^{(r)}=\sum_{j=1}^{r}2^{-jn},\qquad
 w_n^{(\infty)}=\frac1{2^n-1}.
\]
The \emph{order} $r$ counts the terms kept at each exponent $n$.
The \emph{depth} counts the exponents examined.

\begin{theorem}[Fixed orders]\label{thm:main}
For every integer $2\le r\le16\,384$ there is exactly one set
$A_r\subseteq\{2,3,\ldots\}$ satisfying
\[
 \sum_{n\in A_r}w_n^{(r)}=\frac12 .
\]
This set is infinite.
\end{theorem}
\begin{proof}
Apply Theorem~\ref{main} with every later order equal to $r$.
Lemma~\ref{lem:unique} gives uniqueness.
\end{proof}

\subsection*{From carry pinning to reset chains}
The first paper in this series \cite{Earlier}, hereafter Part~I, developed the
carry-pinning method for this problem. It bounded the incoming carry,
gave a quasi-polynomial bound for the length of a decision window,
and certified orders $2$ through $30$. Cook
\cite[Theorem 8.9 and Observation 9.19]{CookSurface} gives a finite
decision procedure and certificates for orders $3$ through $22$.

A reset is a place where the incoming carry must vanish for every
choice of support. Part~I bounded the distance one might need to
look ahead from an arbitrary position. Here we can choose where to
end each block. Starting at a reset boundary $m$, we need just one
further reset boundary in $(m,2m]$. Every proper divisor of a position
in that interval is at most $m$, so its digit is known. This makes
the next block an explicit binary subtraction
(Lemma~\ref{block}). A chain of such boundaries replaces the search
for a maximal window over a full period.

\subsection*{What the certificate proves}
The initial words depend on $r$. The reset boundaries do not.
Section~\ref{sec:explicit} joins the common finite list to an
infinite chain and proves a stronger assertion in which the later
orders can be prescribed separately. Theorem~\ref{growth} allows a
growing bound and even some untruncated weights.
Section~\ref{sec:open} treats the original series separately.
Part~I reports a carry-pinning computation through $10^8$.
Proposition~\ref{large} verifies a prefix interval through $2^{31}+64$
by a different test. The longer certificate through $2^{54}+80$
belongs to the companion paper \cite{Selected}.

\section{Fixed orders and the limit}\label{sec:finite-orders}
A Boolean representation has digits $e_n\in\{0,1\}$ with
$\sum_n e_nw_n^{(r)}=1/2$. For $r\ge2$ we must have $e_1=0$.
We recall two elementary facts used in Part~I and in Cook's
research record \cite{Earlier,CookSurface}.

\begin{lemma}[Uniqueness]\label{lem:unique}
For $2\le r\le\infty$ the greedy algorithm finds the unique
representation if one exists.
\end{lemma}
\begin{proof}
Summing over exponents first gives
\[
 \sum_{k>n}w_k^{(r)}
 =\sum_{j=1}^{r}\frac{2^{-jn}}{2^j-1}<w_n^{(r)} .
\]
The inequality is strict already at $j=2$. Thus the intervals
corresponding to the two choices at $n$ are disjoint.
\end{proof}

\begin{theorem}[Compactness]\label{thm:compact}
If $1/2$ is representable at infinitely many distinct finite orders,
it is representable by an infinite subsum of the original weights.
\end{theorem}
\begin{proof}
Take orders tending to infinity. A diagonal subsequence makes every
fixed digit eventually constant. The weights converge at each exponent,
and the tail beyond $N$ is bounded by
$\sum_{n>N}(2^n-1)^{-1}$ uniformly in the order. Passing to the limit
gives the required sum. The odd-denominator argument excludes finite
support.
\end{proof}
Theorem~\ref{thm:main} supplies only finitely many orders.
Allowing the order to grow with $n$ in a single representation
does not give the sequence required by Theorem~\ref{thm:compact}.

\section{Extending a Boolean prefix}\label{sec:boundary}
Fix an integer $R\ge2$. Prescribe an order $1\le r_d\le R$ at each
exponent $d$. For digits with $e_1=0$, put
\[
 S_t=\sum_{\substack{jd=t\\2\le j\le r_d}}e_d,\qquad
 I_m=2^{m-1}-\sum_{t=2}^m(e_t+S_t)2^{m-t}.
\]
Thus $I_1=1$ and $I_t=2I_{t-1}-e_t-S_t$.
The integer $I_m$ measures the deficit through binary place $m$.
The weights selected up to exponent $m$ may still contribute at
later binary places.

\subsection{Reset positions and boundaries}
Write $L_R=\operatorname{lcm}(2,\ldots,R)$ and set
\[
 d_R(t)=\#\{j:2\le j\le R,\ j\mid t\},\qquad
 U_R(q)=\sum_{i\ge0}\frac{d_R(q+i)}{2^{i+1}}
 =\sum_{j=2}^R\frac{2^{-1-((-q)\bmod j)}}{1-2^{-j}} .
\]
The last identity sums the geometric progression for each $j$,
using least nonnegative residues. The function is $L_R$-periodic.
In the convention of Part~I, $q$ is a reset position if $U_R(q)<1$.
We call $m=q-1$ the corresponding \emph{reset boundary}.
Write $G(R)$ for the largest gap between successive reset positions.
For $q\equiv1\pmod{L_R}$ the periodic reset of
\cite[Lemma~4.1]{Earlier} follows from
$U_R(q)=\sum_{j=2}^R(2^j-1)^{-1}<2/3$.

At any reset boundary, an infinite representation must have $I_m=1$.
Indeed,
\[
 0<I_m=\sum_{i\ge1}(e_{m+i}+S_{m+i})2^{-i}
 \le 1+U_R(m+1)<2.
\]
Positivity uses infinite support. For a constant finite order $r\ge2$,
this is automatic. If the last selected exponent were $n$, the term
$2^{-rn}$ would occur exactly once at the last binary place. After
multiplication by $2^{rn}$ the sum would be odd and the target even.

\subsection{A block as a binary integer}
\begin{lemma}[Block extension]\label{block}
Suppose $I_m=1$ and $m<b\le2m$. Put $\ell=b-m$ and
$A=\sum_{i=1}^{\ell}S_{m+i}2^{\ell-i}$.
The prefix extends to $I_b=1$ if and only if $A<2^\ell$.
In that case the next $\ell$ digits are uniquely determined.
In particular, a reset boundary at $m$ suffices.
\end{lemma}
\begin{proof}
Every proper divisor of $m+i\le2m$ is at most $m$, so $A$ depends
only on the prefix and its assigned orders. Iterating the recurrence
shows that $I_b=1$ is equivalent to
\[
 \sum_{i=1}^{\ell}e_{m+i}2^{\ell-i}=2^\ell-1-A .
\]
The right side has an $\ell$-digit binary expansion, allowing leading
zeros, precisely when $0\le A<2^\ell$. At a reset,
$2^{-\ell}A\le U_R(m+1)<1$.
\end{proof}

\begin{remark}[A two-digit example]
Take order $2$, $e_2=1$ and $m=2$. Then $I_2=1$ and
$U_2(3)=1/3$. For $b=4$ the old prefix gives $S_3=0$ and $S_4=1$.
Thus $A=1$, and $2^2-1-A=2$ has binary digits $10$.
The extension selects exponent $3$ and skips $4$, giving $I_4=1$.
\end{remark}

\begin{proposition}[Reset chain]\label{chain}
Let $m_0<m_1<\cdots$ be reset boundaries with $m_{j+1}\le2m_j$.
A prefix through $m_0$ extends to a representation of $1/2$ with
infinite support if and only if $I_{m_0}=1$. This extension is unique
among infinite representations of the given prefix.
\end{proposition}
\begin{proof}
Necessity follows from the reset inequality above. For sufficiency
apply Lemma~\ref{block} successively. At every boundary $m_j$ the
sum through binary place $m_j$ equals $1/2-2^{-m_j}$. Monotone
convergence gives the asserted sum. Finite support would leave only
finitely many binary contributions, after which $I_t$ would double
at every step. Uniqueness follows because every infinite extension
must have $I_{m_j}=1$ at each boundary.
\end{proof}

\section{Locating reset positions by a sieve}
We recall the reset sieve of Part~I \cite[Section~4]{Earlier}.
We include its estimates because Section~\ref{sec:explicit} needs
an explicit starting point for the infinite part of the chain.
The decision bound below uses only reset boundaries.
At a fixed order $r$ the reset positions are periodic modulo $L_r$. We now bound the gaps without scanning a period. Put
\[
\tau=\lceil\log_2r\rceil+3,\qquad\kappa=\tau+1,\qquad\sigma=2\kappa,\qquad\Lambda_r=\prod_{p\le\sigma}p^{\lfloor\log_pr\rfloor},
\]
and let $\mathcal P_r$ be the set of primes in $(\sigma,r]$ (possibly empty). Thus $\Lambda_r$ is the $\sigma$-smooth part of $L_r$, and $L_r=\Lambda_r\prod_{p\in\mathcal P_r}p^{\lfloor\log_pr\rfloor}$.

\begin{lemma}[Sufficient condition for a reset]\label{lem:killer}
Let $i\equiv1\pmod{\Lambda_r}$, and suppose that no prime of $\mathcal P_r$ divides any of $i,i+1,\dots,i+\tau$. Write $d(n)$ for the number of divisors of $n$. Then
\begin{enumerate}\renewcommand{\labelenumi}{\textup{(\roman{enumi})}}
\item $d_r(i+a)\le d(1+a)-1$ for $0\le a\le\tau$, with equality when $1+a\le r$; in particular $d_r(i)=0$;
\item $i$ is a reset position: $U_r(i)<1$.
\end{enumerate}
\end{lemma}
\begin{proof}
(i) Let $2\le j\le r$ divide $i+a$. No prime factor of $j$ lies in $\mathcal P_r$, and all are at most $r$, so they are at most $\sigma$; each prime power in $j$ is at most $r$, so $j\mid\Lambda_r$. Since $i+a\equiv1+a\pmod j$, we get $j\mid1+a$. Conversely, a divisor $j\in[2,r]$ of $1+a$ satisfies $j\le\kappa<\sigma$, so $j\mid\Lambda_r$ and $j\mid i+a$. Hence $d_r(i+a)$ counts the divisors of $1+a$ in $[2,r]$.

(ii) Since $d_r\le r-1$ and $2^\tau\ge8r$,
\[
U_r(i)=\sum_{t\ge0}\frac{d_r(i+t)}{2^{t+1}}\le\sum_{n=1}^{\tau}\frac{d(n)-1}{2^n}+\frac{r-1}{2^\tau}<\frac23+\frac18<1,
\]
because $\sum_{n\ge1}(d(n)-1)2^{-n}=\sum_{k\ge2}(2^k-1)^{-1}<2/3$.
\end{proof}

The positions of Lemma~\ref{lem:killer} are those $i=1+\Lambda_rx$ for which $x$ avoids, modulo each $p\in\mathcal P_r$, the $\kappa$ classes $-(1+a)\Lambda_r^{-1}$ with $0\le a\le\tau$. These classes are distinct, because $1\le1+a\le\kappa<p$. The gaps of such a set are bounded by an elementary sieve.

\begin{proposition}[A Bonferroni sieve]\label{prop:bonferroni}
Let $\kappa\ge1$, let $\mathcal P$ be a finite set of primes $p>2\kappa$, and for each $p\in\mathcal P$ let $F_p\subseteq\mathbb Z/p\mathbb Z$ have $\kappa$ elements. Put $\lambda=\sum_{p\in\mathcal P}\kappa/p$ and let $m$ be an odd integer with $m+1\ge\max(e^2\lambda,\lambda+\kappa+1)$. Then every interval of $h\ge2(1+\kappa|\mathcal P|)^me^{\lambda+\kappa}$ consecutive integers contains an $x$ with $x\bmod p\notin F_p$ for all $p\in\mathcal P$.
\end{proposition}
\begin{proof}
Let $I$ be such an interval and $N$ the number of admissible $x\in I$. For $S\subseteq\mathcal P$ let $N_S$ be the number of $x\in I$ with $x\bmod p\in F_p$ for all $p\in S$. By the Chinese remainder theorem this condition defines $\kappa^{|S|}$ classes modulo $d_S=\prod_{p\in S}p$, each meeting $I$ in $h/d_S+\theta$ elements with $|\theta|<1$. By the Bonferroni inequalities, since $m$ is odd,
\[
N\ge\sum_{|S|\le m}(-1)^{|S|}N_S\ge h\sum_{j=0}^m(-1)^je_j-\sum_{j=0}^m\binom{|\mathcal P|}{j}\kappa^j,
\]
where $e_j$ is the $j$th elementary symmetric function of the numbers $y_p=\kappa/p$. Applying the Bonferroni inequalities to independent events of probabilities $y_p$ gives $\sum_{j\le m}(-1)^je_j\ge V-e_{m+1}$, where $V=\prod_{p\in\mathcal P}(1-y_p)$. Now $e_{m+1}\le\lambda^{m+1}/(m+1)!\le(e\lambda/(m+1))^{m+1}\le e^{-(m+1)}\le e^{-\lambda-\kappa-1}$. Since $0<y_p<1/2$ and $\log(1-y)\ge-y-y^2$ on $[0,1/2]$, and $\sum_{p>2\kappa}p^{-2}<1/(2\kappa)$, we have $V\ge e^{-\lambda-\kappa/2}\ge e^{-\lambda-\kappa}$, so $V-e_{m+1}>V/2\ge e^{-\lambda-\kappa}/2$. Finally $\sum_{j\le m}\binom{|\mathcal P|}j\kappa^j\le(1+\kappa|\mathcal P|)^m$. Hence $N>he^{-\lambda-\kappa}/2-(1+\kappa|\mathcal P|)^m\ge0$.
\end{proof}

\begin{theorem}[Quasi-polynomial decision length]\label{thm:quasi}
For $r\ge2$ let $\lambda=\sum_{p\in\mathcal P_r}\kappa/p$, let $m$ be the least odd integer with $m+1\ge\max(e^2\lambda,\lambda+\kappa+1)$, and put
\[
H_r=\bigl\lceil2(1+\kappa\,\pi(r))^me^{\lambda+\kappa}\bigr\rceil,\qquad G_*(r)=\Lambda_r(H_r+1).
\]
Every interval of $G_*(r)$ consecutive integers contains a position satisfying the hypotheses of Lemma~\ref{lem:killer}. Consequently
\[
G(r)\le G_*(r),
\]
and $\log G_*(r)=O\bigl((\log r)^2\log\log r\bigr)$. In particular, representability at order $r$ is decidable from the first $2G_*(r)$ digits of the greedy word.
\end{theorem}
\begin{proof}
By Proposition~\ref{prop:bonferroni}, with $\mathcal P=\mathcal P_r$ and the classes described before it, every $H_r$ consecutive integer values of $x$ contain an admissible one, since $|\mathcal P_r|\le\pi(r)$. An interval of $\Lambda_r(H_r+1)$ consecutive integers contains the numbers $1+\Lambda_rx$ for at least $H_r$ consecutive $x$, hence a position of Lemma~\ref{lem:killer}. Such positions are resets by Lemma~\ref{lem:killer}(ii), which gives the bound for $G(r)$.

For the growth, $\kappa\le\log_2r+5$, and Mertens' estimate \cite{RS} gives $\lambda=O(\kappa\log\log r)$ as $r\to\infty$. Hence $m=O(\log r\log\log r)$ and $\log\Lambda_r\le\pi(\sigma)\log r=O((\log r)^2)$. Substitution gives the asserted bound for $\log G_*(r)$.

Put $G=G_*(r)$. Choose a reset boundary $b$ in $[G,2G-1]$ by testing the rational expression for $U_r(b+1)$. Starting with remainder $1/2$, take a weight whenever it does not exceed the current remainder. Compute $I_b$ for this greedy prefix. If a representation exists, uniqueness forces this prefix, and the reset inequality forces $I_b=1$. Conversely if $I_b=1$, every interval $(b,2b]$ from this and subsequent boundaries contains another reset, so Proposition~\ref{chain} gives a representation. This is a length bound, independent of the cost of exact rational arithmetic.
\end{proof}
\section{Explicit range and variable tails}\label{sec:explicit}
We use $r_d$ for the order assigned to exponent $d$ and $w_d^{(r_d)}$ for its weight. A proof for a range of orders only needs suitably spaced resets along a single increasing sequence of positions. This removes the need to compute the largest gap over a whole period.
\begin{theorem}[One chain for all orders, computer-assisted]\label{main}
For every integer $2\le r\le16\,384$ there is an infinite set $A_r\subseteq\{2,3,\ldots\}$ such that
\[
                  \sum_{d\in A_r} w_d^{(r)}=\frac12 .
\]
For each $r$, one may even prescribe a separate order $r_d\in[1,16\,384]\cap\mathbb Z$ at every $d>185\,640$, keeping order $r$ through that depth. The resulting weights still admit an infinite Boolean representation of $1/2$.
\end{theorem}
\noindent The supports can depend on the orders. The computation checks a finite prefix and 2,288 reset positions. A sieve proves that the construction continues indefinitely. The prefix computation does not scan a full period of any divisor function.
\subsection{Initial data}
From here through the fixed-order construction take $R=16\,384$. The program \texttt{orders.cpp} checks $I_{185640}=1$ separately for each of the 16,383 orders. Its final pass recomputes every coefficient by adding one at $d,2d,\ldots,\min(r,\lfloor185640/d\rfloor)d$ for each selected $d$. The check is independent of all intermediate guesses. Orders assigned to later exponents do not enter this verification.

\subsection{Certifying an infinite sequence of resets}\label{sec:chain}
\subsubsection{The finite part}
\noindent The file \texttt{chain.txt} contains 2,288 increasing integers beginning at $185\,640$ and ending above $2^{2304}$. The first six are
\[
185\,640,\quad344\,820,\quad663\,600,\quad1\,288\,980,\quad2\,562\,420,\quad5\,121\,480 .
\]
For each boundary the independent Python check tests
\[
 (R-1)+\sum_{i=1}^{64}d_R(m+i)\,2^{64-i}<2^{64}.
\]
The term $R-1$ covers the entire remaining tail after scaling. The largest left side is $18\,446\,156\,680\,659\,314\,514$, below $2^{64}=18\,446\,744\,073\,709\,551\,616$. The same check verifies $m<b\le2m$ at every adjacent pair.

\subsubsection{The infinite part}
\noindent We specialize the sieve used for Theorem~\ref{thm:quasi} and give the details to make the threshold reproducible. Put
\[
 W=\prod_{p\le34}p^{\lfloor\log_p R\rfloor},\qquad
 \mathcal P=\{p\text{ prime}:34<p\le R\},\qquad h=2^{2100}.
\]
For $m=Wx$, exclude the 17 classes of $x\bmod p$ that would make some $m+i$, $1\le i\le17$, divisible by $p\in\mathcal P$. At any surviving $x$, every $2\le j\le R$ dividing such an $m+i$ divides $W$, hence $i$. Conversely each divisor $j\ge2$ of $i$ divides $m+i$. Therefore
\[
 U_R(m+1)\le \sum_{j\ge2}\frac1{2^j-1}+(R-1)2^{-17}
 < \frac23+\frac18<1 ,
\]
where $1/(2^j-1)\le(4/3)2^{-j}$ for $j\ge2$, with strict inequality for $j>2$.

To see that such an $x$ exists in every interval of $h$ consecutive integers, set $y_p=17/p$ and $\lambda=\sum y_p$. The verifier gives $\#\mathcal P=1889$, $\lambda<17$ and $W\le2^{154}$. Bonferroni through odd order 127 and the Chinese remainder theorem give a lower bound for the survivor count of
\[
 h\left(\prod_{p\in\mathcal P}(1-y_p)-\frac{\lambda^{128}}{128!}\right)
       -(1+17\#\mathcal P)^{127}.
\]
Indeed each $k$-fold intersection has $17^k$ classes modulo the corresponding prime product, with error at most one per class. For the independent model the omitted error is bounded by the elementary symmetric sum of order 128, at most $\lambda^{128}/128!$.

As $y_p<1/2$, the product is at least $e^{-2\lambda}>e^{-34}$. The factorial term is at most $(17e/128)^{128}<2^{-128}$, so the parentheses exceed $2^{-51}$. The last term is below $2^{2032}$, and the bound is positive. Every interval $(m,2m]$ with $m\ge2^{2304}$ contains at least $h$ consecutive multiples of $W$. The last verified boundary therefore starts an infinite continuation of the list. Proposition~\ref{chain} applies to each initial word, independently of the prescribed later orders. This proves Theorem~\ref{main}.

\subsection{Growing orders and some full weights}
\noindent Write $a(d)=2^{v_2(d)}$ for the largest power of two dividing $d$. Define
\[
 k(x)=\max\left(14,\left\lfloor(\log_2(x)/16)^{1/3}\right\rfloor\right),
 \qquad E=\{d\ge2:2^{20}\mid d,\ a(d)\ge2\log_2 d\}.
\]
\begin{theorem}\label{growth}
Keep any one of the 16,383 initial orders in Theorem~\ref{main} through $185\,640$. At every later $d$ prescribe any integer $1\le r_d\le 2^{k(d)}$, with the additional option $r_d=\infty$ for any $d\in E$. Then there is an infinite Boolean support with sum $1/2$ for these weights.
\end{theorem}
\noindent For example, all powers of two from $2^{20}$ on belong to $E$. The theorem allows those weights to be exact. It does not prescribe which exponents are selected. The cap elsewhere tends to infinity with $d$, while the orders on the initial prefix remain bounded.

\subsubsection{What a block needs}
\noindent For an extension from $b$ to $c\le2b$, Lemma~\ref{block} only needs $\sum_{i=1}^{c-b}S_{b+i}2^{-i}<1$. All contributing exponents are at most $b$. Finite orders contribute at most $U_R(b+1)$ for any $R\ge2^{k(b)}$. Contributions of full orders are bounded by
\[
 F_b=\sum_{\substack{d\in E\\ d\le b}}\ \sum_{\substack{i\ge1\\d\mid b+i}}2^{-i}.
\]
At every boundary $b$ in the supplied list, $b<2^{2305}$ and the next strictly larger multiple of $2^{20}$ is at least 2,824 positions away. The verifier checks both facts. Hence $F_b\le b\,2^{1-2824}<2^{-64}$, within the margin in Section~\ref{sec:chain}, and $k(b)=14$.

\subsubsection{Choosing the next boundary}
\noindent Given $m\ge2^{2304}$, put $k=k(2m)$, $R=2^k$, $H=k+3$. Let $Q$ be the smallest power of two at least $\log_2(2m)+64$. We will find $m<b\le2m$ with $Q\mid b$ and $U_R(b+1)<2/3+1/8$. For such a $b$, each $a(d)\le Q$ divides $b$, so any admissible $i$ for that $d$ is a multiple of $a(d)$. When $a(d)>Q$, it is $Q$ that must divide $i$. Consequently
\[
 F_b\le\sum_{d\ge 2^{20}}\frac1{d^2-1}+\frac{b}{2^Q-1}
 < 2^{-18}+2^{-63}.
\]
Here $2^{a(d)}\ge d^2$ for $d\in E$, and the first sum telescopes. This leaves ample room for the finite orders. Such boundaries can be chained from the end of the verified list. At each step the bound applies at the starting boundary, regardless of the following choice.

\subsection{A sieve with a growing cutoff}
\noindent We prove the existence asserted above. Use the modulus and prime set
\[
 W'=\operatorname{lcm}\left(Q,\prod_{p\le2H}p^{\lfloor\log_p R\rfloor}\right),
 \qquad \mathcal P=\{p\text{ prime}:2H<p\le R\}.
\]
Write $b=W'x$. For each $p\in\mathcal P$ exclude the $H$ classes of $x$ for which $p\mid b+i$ for some $1\le i\le H$. The modulus $W'$ is coprime to all these primes. The argument in Section~\ref{sec:chain} gives $U_R(b+1)<2/3+(R-1)2^{-H}<2/3+1/8$ whenever $x$ survives.

\subsubsection{The initial range}
\noindent For $k=14$, $H=17$ and $\log_2(2m)<16\cdot15^3$. Thus $Q\le 2^{16}$ and $W'\le 2^{170}$. The same primes, number of excluded classes and interval length $h=2^{2100}$ as in Section~\ref{sec:chain} apply. Since $hW'\le m$, the required interval contains $h$ consecutive multiples of $W'$.

\subsubsection{All larger cutoffs}
\noindent Let $k\ge15$. Then $16k^3\le\log_2(2m)<16(k+1)^3$, so $Q\le2^{2k}$ and $W'\le 2^{2Hk+2k}$. Set $L=4Hk$ and $h=2^{9Hk^2}$. In the sieve of Section~\ref{sec:chain} use odd order $L-1$ and put
\[
 y_p=H/p,\qquad \lambda=\sum_{p\in\mathcal P}y_p
 \le H\sum_{n=2}^R\frac1n\le Hk\log 2.
\]
Here $\log$ without subscript is natural. Because $y_p<1/2$,
\[
 \prod_{p\in\mathcal P}(1-y_p)\ge e^{-2\lambda}\ge2^{-2Hk},
 \qquad \frac{\lambda^L}{L!}\le\left(\frac{e\log 2}{4}\right)^L<2^{-4Hk}.
\]
As $1+H\#\mathcal P\le 2^{2k}$, the survivor count in any $h$ consecutive integers is at least
\[
 h\big(2^{-2Hk}-2^{-4Hk}\big)-2^{8Hk^2}>0.
\]
Finally $9Hk^2+2Hk+2k<16k^3-1$ for $k\ge15$, so $hW'\le m$. This gives the required boundary at every step.

\subsubsection{Passage to the sum}
\noindent Along these boundaries the sum through binary place $b$ equals $1/2-2^{-b}$. Its limit gives the claimed representation. If the support were finite, choose a late boundary beyond all contributions of its finite orders. The remaining scaled contribution would be at most $F_b<1$, contradicting $I_b=1$. This proves Theorem~\ref{growth}. \hfill$\square$

\section{Testing the original series}\label{sec:open}
\begin{proposition}[Original weights, finite depth]\label{large}
Set $N=2^{31}+64=2\,147\,483\,712$. There is a set $B\subseteq[2,N]$ with $1\,073\,720\,435$ elements for which
\[
 0<\frac12-\sum_{d\in B}w_d^{(\infty)}<2^{-N}.
\]
The binary choices through $N$ are therefore compatible with the full tail interval and are forced for any exact representation of $1/2$.
\end{proposition}
\noindent This is finite evidence. In particular it does not show that the carry-pinning algorithm runs to $N$. The two checks here reconstruct a word and independently verify an exact bound on its remainder.

\noindent For $r_d=\infty$, define $S_t,I_m$ as in Section~\ref{sec:boundary}. Once a prefix through $m$ is fixed, let $C_m(t)=\sum_{d\mid t,\,d\le m}e_d$. Geometric expansion gives the exact identity
\[
 \rho_m:=2^m\left(\frac12-\sum_{d=2}^{m}\frac{e_d}{2^d-1}\right)
 = I_m-\sum_{i\ge1} C_m(m+i)2^{-i}.
\]
Always $0\le C_m(t)\le m$. Thus the first $H$ places in the sum give an interval enclosure of width $m2^{-H}$ that uses only integer arithmetic.

\subsection{Generation and independent verification}
\noindent The program \texttt{half.cpp} starts at 128 digits and extends from $m$ to $b=2m-64$. All proper divisors through $b+64$ are known. It predicts the terminal integer using 64 further binary positions, reconstructs the new block backwards and checks agreement with the preceding endpoint. The packed file uses the most significant bit first, starting at $e_1$.

The separate program \texttt{verify.cpp} reads that word. For each $t$ it enumerates divisor pairs by their smaller member, counts a square root only once, and computes $I_t$ forwards. The code does not rely on the generator's carry predictions. For the final tail it sums 60 places, setting
\[
 V=2^{60}I_N-\sum_{i=1}^{60} C_N(N+i)2^{60-i}.
\]
It verifies $V-N>0$ and $V<2^{60}$. The observed bounds are
\[
 \frac{986\,169\,178\,911\,969\,632}{2^{60}}
 \le \rho_N\le
 \frac{986\,169\,181\,059\,453\,344}{2^{60}}.
\]
\begin{center}
\begin{tabular}{@{}rrr@{}}
\toprule
Depth $m$ & Selected exponents & $I_m$\\
\midrule
100,000,000 & 50,009,676 & 6\\
1,000,000,000 & 499,996,456 & 13\\
2,147,483,712 & 1,073,720,435 & 4\\
\bottomrule
\end{tabular}
\end{center}
\noindent This proves the remainder estimate in Proposition~\ref{large}. Since the remaining tail $T_N=\sum_{d>N}w_d^{(\infty)}$ exceeds $2^{-N}$, the target is in the prefix interval. For any $n$, $T_n=\sum_{j\ge1}2^{-jn}/(2^j-1)<w_n^{(\infty)}$. Hence the two child intervals of any prefix are disjoint. This proves that the verified word is forced if an exact solution exists.

\subsection{What the computation rules out}
\noindent No gap can reject $1/2$ through depth $N$. The distance to the full Boolean sum set is less than $2^{-N}$, by using the finite word alone. The conclusion concerns this finite depth. No statistical extrapolation from these digits enters the proof.

\subsection{Limits of the extension argument}
\subsubsection{The discontinuity in the proposed correction}
\noindent If $y=\sum e_d2^{-d}$, the proposed correction to the binary sum is
$D(y)=\sum e_d/(2^d(2^d-1))$. A solution would satisfy $y=1/2-D(y)$. Agreement through $m$ makes the remaining correction $O(4^{-m})$, but crossing a dyadic boundary of reduced denominator $2^n$ changes the limiting digit strings from a zero followed by ones to a one followed by zeros. The jump of $D$ is exactly $w_n^{(\infty)}-T_n>0$, since the ordinary binary parts cancel. The direct map is therefore discontinuous on any nontrivial interval of binary inputs. This prevents direct use of a continuous fixed point theorem on an interval. The comparison with continuous adjustment was motivated by Gu \cite{Gu}.

\subsubsection{A limit on support-independent resets}
\noindent There is a stronger obstruction here than the size of the period. For an arbitrary Boolean completion let $X_q=\sum_{i\ge0} S_{q+i}2^{-i-1}$ for the original weights. The initial choices $e_2=e_3=e_6=1$ are forced by the verified prefix. Here the continuations need not represent the target.

\begin{proposition}
If $e_2=e_3=e_6=1$, $q>24$ and the known prefix ends at $6\le h<q/4$, some Boolean completion gives $X_q\ge1$. In particular the prefix alone cannot force a zero carry at $q$ by bounding $X_q$ above for every completion.
\end{proposition}
\begin{proof}
Take every digit past $h$ to be one. If $q$ is even or divisible by 3, the divisor 2 or 3 and its complementary divisor already give $S_q\ge2$. Otherwise $q$ is odd. Whenever $6\mid t$ for $t\ge q$, the divisors $2,3,6,t/2$ give $S_t\ge4$. If $q\equiv2\bmod3$, apply this at $q+1$.

In the remaining case $q\equiv1\bmod3$, we have $S_{q+1}\ge2$ and $S_{q+2}\ge2$ from factors 2 and 3 respectively. The multiple of 4 among $q+1,q+3$ has at least three selected proper divisors $2,t/2,t/4$. If it is $q+1$, the lower bound is $3/4+2/8=1$. Otherwise $6\mid q+5$ and the lower bound is
\[
             2/4+2/8+3/16+4/64=1 .
\]
All complementary divisors used here exceed $h$.
\end{proof}
\noindent This leaves open the use of longer known prefixes, forced nonzero carries, or relations between different positions. It gives no negative verdict on membership of $1/2$.

\subsection{A one-sided test for the first forbidden gap}\label{sec:filter}
There is a forward test that needs only the old prefix to exclude a first failure anywhere in a block. Unlike the reconstruction above, it need not decide a carry at zero. Say that a target is feasible through $m$ when the residual lies in $[0,T_m]$ for some prefix. Every earlier choice is then forced.

\begin{proposition}\label{prop:window}
Suppose $1/2$ is feasible through $m$, and $2\le L\le m$ with $2m\le 2^L$. For $m<y\le2m-L+1$ put
\[
 B_y=\sum_{j=0}^{L-1}2^{L-1-j}C_m(y+j),\qquad
 G_y=(2^{L-1}-B_y)\bmod 2^L
\]
using least nonnegative residues. If the first failure occurs at $y$ then
\[
                         1\le G_y\le y-1 .
\]
Consequently excluding this interval at every site certifies the whole block.
\end{proposition}
\begin{proof}
Assume a first failure at $y$ and scale the remainder immediately before it by $2^{y-1}$, obtaining $r$. The forbidden gap gives
\[
 \tfrac12<2^{y-1}T_y<r<\frac{2^{y-1}}{2^y-1}
 <\tfrac12+2^{-y}.
\]
For $0\le j<L$ every proper divisor of $y+j$ is at most $m$ and $y+j\ge y$, so the contributions from the selected indices below $y$ equal $C_m(y+j)$. Expanding the geometric series modulo one gives
\[
 r\equiv -2^{-L}B_y-E\pmod1,\qquad
 0\le E\le(y-1)2^{-L}.
\]
Thus $2^L(r-1/2+E)$ is a strictly positive integer congruent to $G_y$ modulo $2^L$ and smaller than $y$. Since $y\le2m\le2^L$, it equals $G_y$.
\end{proof}
\noindent For a separate finite test we take $L=64$ and start at $m=128$ with an exact rational calculation. The program \texttt{check\_window.py} additionally checks $(-B_y)\bmod 2^L>y-1$ to recover each selected bit without ambiguity near zero. Indeed $0\le r\le 2^{y-1}T_{y-1}<1+2^{1-y}$ before a first failure by the geometric expansion of the tail. The residue exclusions force the fractional part of $r$ to be at least $2^{-L}\ge2^{1-y}$, ruling out $r\ge1$. Thus under these two exclusions $r$ is between zero and one, and the half containing it is determined by $(-B_y)\bmod 2^L$. The gap is excluded, so the upper half selects the index. This inductive check through $1\,048\,640$ in 14 blocks gives $525\,306$ selected indices. The minimum $G_y$ in these blocks is $1\,629\,658\,763\,061$ at $y=299\,951$. The packed result agrees with the backward reconstruction. This tests the criterion within the range of Proposition~\ref{large}.

\subsection{The remaining issue}
The same chain works at every order in the certified range because we can bound all the divisor contributions by $d_{16\,384}$. To use Theorem~\ref{thm:compact}, one would need successful common orders tending to infinity. Theorem~\ref{growth} keeps the order on the initial segment bounded, and Proposition~\ref{large} leaves open whether a later gap excludes $1/2$ for the original weights.

\section*{Reproducibility}
In the verification directory, \texttt{bash replay.sh orders} checks the chain and all initial words, and \texttt{bash replay.sh half} generates the original-weight word and verifies its remainder independently. The script \texttt{check\_blocks.py} in the source directory tests Lemma~\ref{block} on small examples.
\section*{Use of AI tools}
This paper was prepared with AI assistance as part of a research programme using tools from Orchestration AI, Anthropic, OpenAI and Orly AI. These tools assisted with the development and checking of mathematical arguments, literature search, computational work and drafting text. The author directed the research, provided oversight of the work, made the decisions on its scope and presentation, reviewed the content and takes full responsibility for it.

\end{document}